\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{placeins}

\hypersetup{
  pdftitle={Gaussian Continued Fractions
    of the Non-Real Zeros of the Goodspeed Function},
  pdfauthor={Samuel A. Hambleton},
  pdfsubject={Gaussian continued fractions
    and Goodspeed zeros}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Continued Fractions and the Goodspeed Function]{Gaussian Continued Fractions\\
of the Non-Real Zeros of the Goodspeed Function
}

\author{Samuel A. Hambleton}

\date{26 November, 2026}

\subjclass[2020]{Primary 11A55;
Secondary 30C15, 11K06, 33B15.}

\keywords{Goodspeed function, Gaussian continued
fractions, non-real zeros, equidistribution,
symbolic digit frequencies, inverse reconstruction.}

\begin{document}

\maketitle

\begin{abstract}
We investigate Gaussian continued fractions of the
phase coordinates associated with the non-real zeros
of the Goodspeed function
\[
G(z)=\frac{1}{\pi^2}
\left(
\sin^2(\pi z)+
\sin^2\left(\pi\frac{\Gamma(z)+1}{z}\right)
\right).
\]
An exact logarithmic correction identifies the first
Gaussian continued-fraction digit at sufficiently high
zeros and yields exponential bounds for the next digit.

For a canonical sequence of non-real zeros accumulating
at the origin, we establish four distinct asymptotic
laws for the continued-fraction digits. One of these
integer-valued digit sequences determines the first
two nontrivial coefficients of the underlying
holomorphic germ.

We further prove that the subsequent Gaussian digit
eventually belongs to an explicitly determined alphabet
of 31 Gaussian integers, and calculate the limiting
frequency of every state. The frequency law follows
from the asymptotic geometry of the zero sequence and
equidistribution of a fractional-power phase.

These results provide a continued-fraction and symbolic
description of a distinguished non-real zero family,
independently of conjectures concerning the global
classification of Goodspeed zeros.
\end{abstract}

\section{Introduction}
\label{sec:introduction}

The non-real zeros of an analytic function
may encode discrete mathematical structure
beyond their locations in the complex plane.
In this article, we show that Gaussian
continued fractions of phase coordinates
associated with the Goodspeed function
\cite{HambletonGoodspeed} exhibit explicit
asymptotic digit-growth laws and an
unexpected finite symbolic structure.
For a canonical sequence of non-real zeros
accumulating at the origin, one Gaussian
partial quotient eventually belongs to an
alphabet of exactly 31 Gaussian integers,
each occurring with an explicitly
determined limiting frequency.
Moreover, the asymptotic behaviour of
another integer-valued digit sequence
determines Euler's constant.

These results connect the local geometry
of complex zeros with Gaussian-lattice
approximation and equidistribution.
They also suggest that continued fractions
may provide useful discrete invariants
of analytically defined zero sequences.

The function is defined by
\begin{equation}
\label{eq:intro-goodspeed}
G(z)=\frac{1}{\pi^2}
\left(
\sin^2(\pi z)+
\sin^2\left(\pi\frac{\Gamma(z)+1}{z}\right)
\right).
\end{equation}
Writing
\[
W(z)=\frac{\Gamma(z)+1}{z},
\]
one observes that, for real $x$, the two summands
in \eqref{eq:intro-goodspeed} are nonnegative.
Consequently, a positive real zero must be a
positive integer $n$ for which
\[
\frac{(n-1)!+1}{n}\in\mathbb Z.
\]
By Wilson's theorem
\cite{HardyWright}, these integers are
precisely $1$ and the primes.
 Thus the positive real zeros
of $G$ are precisely
\[
\{1\}\cup\mathbb P.
\]
The non-real zero set, however, is governed by
a different phenomenon. Wherever the quotient
is defined, introduce
\[
S(z)=\frac{\sin(\pi W(z))}{\sin(\pi z)}.
\]
At every non-real zero of $G$, one has
\[
S(z)\in\{i,-i\}.
\]
These two sheet equations give rise to
distinguished analytic zero branches and
associated phase coordinates.

The present article investigates the Gaussian
continued fractions of these phase coordinates.
For
\[
\mu\in\{1,-1,i,-i\},
\]
we consider
\begin{equation}
\label{eq:intro-phase}
\phi_\mu(z)
=
z-\mu W(z)-\frac12.
\end{equation}
The coordinates $\phi_\mu$ were introduced
in the geometric classification framework
of \cite{HambletonGoodspeed}. Here we use them
for a different purpose: to investigate
the discrete information obtained by
successively approximating their values
by Gaussian integers.

Unlike ordinary real continued fractions,
Gaussian continued fractions involve the
two-dimensional lattice $\mathbb Z[i]$.
At each step, a complex number is replaced
by the reciprocal of its displacement
from a nearest Gaussian integer. The
resulting partial quotients therefore
reflect both the size and direction of
small complex displacements. Gaussian continued fractions originated
with Hurwitz \cite{Hurwitz}; for a modern
treatment of continued-fraction expansions
over the Gaussian integers, see
Dani and Nogueira \cite{DaniNogueira}.

The metrical and symbolic properties of
Gaussian continued fractions have been
investigated from several perspectives.
Hiary and Vandehey \cite{HiaryVandehey}
studied the invariant measure of the
Hurwitz complex continued-fraction map,
while Abrams \cite{AbramsFinitePartitions}
investigated finite partitions associated
with complex continued-fraction algorithms.
Further developments concerning symbolic
dynamics and normality appear in
\cite{GarciaRamosEtAl}.

The setting of the present article is
different. Rather than following successive
digits of a generic complex number under
the continued-fraction transformation,
we examine fixed digit positions across
a canonically indexed sequence of complex
zeros. Their limiting frequencies arise
from equidistribution of the indexing
parameter and the geometry of a particular
circular arc, rather than from the
invariant measure of the Hurwitz map.

This suggests a natural question in the
present setting: can the Gaussian
continued-fraction digits of
$\phi_\mu(z)$ reveal quantitative or
symbolic structure in the non-real
zeros of $G$?

We give affirmative answers in two
distinct geometric regimes.

\subsection{Main results}

Our first results concern zeros in the
upper half-plane whose imaginary parts
are sufficiently large. For such zeros,
the trigonometric sheet equation admits
an exact logarithmic normalization.

More precisely, if $G(z)=0$ and
\[
\Im z>
\frac{\operatorname{arsinh}(1)}{\pi},
\]
then, with
\[
\mu=\operatorname{sgn}\Im W(z),
\]
there exists an integer $k$ such that
\begin{equation}
\label{eq:intro-log-correction}
\phi_\mu(z)
=
k+\frac{i}{\pi}
\operatorname{Log}\Lambda(e^{2\pi iz}),
\end{equation}
where
\[
\Lambda(q)=
\frac{2}{1-q+\sqrt{1-6q+q^2}},
\]
with the branches normalized at $q=0$.

The correction in
\eqref{eq:intro-log-correction}
has modulus less than $1/2$.
Consequently, the first Gaussian
partial quotient is exactly $k$.
The next digit, denoted by $a_1$,
satisfies
\begin{equation}
\label{eq:intro-high-digit}
|a_1|
\sim
\frac{\pi}{2}e^{2\pi\Im z}
\end{equation}
as $\Im z\to\infty$ through the
upper non-real Goodspeed zeros.

Thus the first two Gaussian digits
record an integer analytic location
and an exponentially scaled
displacement. These conclusions
hold without assigning the zero
to a global analytic Type.

Our second investigation concerns
a canonical sequence of non-real
zeros accumulating at the origin.
This sequence is constructed locally
from the holomorphic germ
\[
H(z)=z^2W(z)=\Gamma(1+z)+z
\]
and the sheet equation
\[
W(z)-c=-i\mathcal A(z),
\qquad
\mathcal A(z)=
\frac1\pi\operatorname{arsinh}
\bigl(\sin(\pi z)\bigr),
\]
where $c$ is a sufficiently large
positive integer.

The resulting upper zeros $z_c^+$
satisfy
\begin{equation}
\label{eq:intro-tail-geometry}
\Re z_c^+\sim c^{-1/2},
\qquad
\Im z_c^+\sim\frac1{2c^2}.
\end{equation}
In particular, they approach the
origin along a quartic cusp.

For each orientation $\mu$, write
\[
\phi_\mu(z_c^+)
=
[a_0^{(\mu)}(c);
 a_1^{(\mu)}(c),
 a_2^{(\mu)}(c),\ldots]_{\mathbb Z[i]}.
\]
We prove that the first two digits
eventually stabilize in the form
\[
a_0^{(\mu)}(c)=-\mu c,
\qquad
a_1^{(\mu)}(c)=-2.
\]
The third digit, however, exhibits
four different asymptotic laws:
\begin{equation}
\label{eq:intro-four-laws}
\begin{aligned}
a_2^{(1)}(c)
&\sim \frac{-1+i}{8}\sqrt c,\\
a_2^{(-1)}(c)
&\sim \frac{-1-i}{8}\sqrt c,\\
a_2^{(-i)}(c)
&\sim -\frac18\sqrt c,\\
a_2^{(i)}(c)
&\sim -\frac{3}{4\pi^2}c^{3/2}.
\end{aligned}
\end{equation}
These are asymptotic equivalences
in the complex plane.

The exceptional $c^{3/2}$ growth
arises from a cubic cancellation in
the analytic correction
\[
K_i(z)
=
z-\mathcal A(z)
=
\frac{\pi^2}{3}z^3+O(z^5).
\]
For the other three orientations,
the corresponding corrections have
simple zeros at the origin. The
different orders of vanishing become
different growth exponents after
the reciprocal operations of the
continued-fraction algorithm.

The exceptional orientation also
provides an inverse-reconstruction
phenomenon. We show that
$a_2^{(i)}(c)$ is eventually a real
integer and that its asymptotic
expansion determines the first two
nonconstant coefficients of $H$.
In particular, Euler's constant
can be recovered from a normalized
limit involving this integer-valued
digit sequence.

The principal symbolic result
concerns the next partial quotient
$a_3^{(i)}(c)$. After subtracting
the diverging integer digit, the
corresponding complete quotient
approaches the circular arc
\begin{equation}
\label{eq:intro-symbolic-arc}
g(t)=\frac1{t+ib},
\qquad
-\frac12\le t\le\frac12,
\qquad
b=\frac9{8\pi^2}.
\end{equation}
We prove that the relevant centred
real phases are uniformly distributed
modulo one. The intersection of the
arc \eqref{eq:intro-symbolic-arc}
with the Gaussian nearest-integer
rounding grid then yields an
explicit finite symbolic law.

Specifically, the digits
$a_3^{(i)}(c)$ eventually belong
to an alphabet of exactly
$31$ Gaussian integers.
Every member of this alphabet
occurs with a strictly positive
limiting frequency, and each
frequency is calculated exactly
as the length of an explicitly
determined parameter interval.

The phenomenon is illustrated in
Figure~\ref{fig:16cells}.
It is important to distinguish
this distribution across the
canonical indices $c$ from a
Gauss--Kuzmin law describing
successive digits within one
continued fraction.

The results combine the local
analytic structure of the
Wilson--Gamma function with
nearest-lattice approximation
and classical equidistribution
methods. The high-zero correction
has a universal character arising
from the trigonometric sheet
equation, whereas the canonical
tail supplies a specific analytic
sequence on which the resulting
digit laws can be evaluated.

No conjecture concerning the
global classification of Goodspeed
zeros is required.

\subsection{Organization of the paper}

Section~\ref{sec:preliminaries}
fixes the Gaussian continued-fraction
convention and constructs the
canonical non-real zero tail.

Section~\ref{sec:logarithmic-correction}
establishes the exact logarithmic
correction and the exponential
digit bounds at high zeros.

Section~\ref{sec:canonical-asymptotics}
derives the four asymptotic digit
laws and the recovery of coefficients
of the Wilson--Gamma germ.

Section~\ref{sec:symbolic-law}
proves the $31$-state theorem,
calculates the limiting frequencies,
and gives explicit examples.

Section~\ref{sec:discussion}
discusses the scope of these
results and possible extensions.

\section{Preliminaries}
\label{sec:preliminaries}

We recall the analytic construction underlying the
canonical non-real zero sequence and fix the
continued-fraction conventions used throughout.
No global classification of the zeros of the
Goodspeed function is assumed.

\subsection{Phase coordinates and Gaussian
continued fractions}

Let
\[
W(z):=\frac{\Gamma(z)+1}{z},
\qquad
G(z):=\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}
{\pi^2},
\]
on their natural holomorphic domain
\[
\Omega_G=\mathbb C\setminus
\{0,-1,-2,\ldots\}.
\]
The associated sheet function is
\[
S(z):=\frac{\sin(\pi W(z))}
{\sin(\pi z)},
\]
with removable singularities filled in
where appropriate.

At every non-real zero of $G$, the
denominator of $S$ is nonzero and
\[
S(z)\in\{i,-i\}.
\]
Indeed,
\[
\pi^2G(z)
=
\bigl(\sin(\pi z)+i\sin(\pi W(z))\bigr)
\bigl(\sin(\pi z)-i\sin(\pi W(z))\bigr).
\]

For
\[
\mu\in\{1,-1,i,-i\},
\]
define the Goodspeed phase coordinate
\[
\phi_\mu(z)
:=
z-\mu W(z)-\frac12.
\]
Our purpose is to study Gaussian
continued fractions of the values
$\phi_\mu(z)$ at selected non-real
zeros of $G$.

For a real number $x$, write
\[
[x]:=\left\lceil x-\frac12\right\rceil.
\]
This is nearest-integer rounding with
half-integer ties directed toward
$-\infty$. Define the corresponding
nearest-Gaussian-integer map by
\[
\mathcal N_-(w)
:=
[\Re w]+i[\Im w].
\]
Thus
\[
w-\mathcal N_-(w)
\in
\left(-\frac12,\frac12\right]
+i\left(-\frac12,\frac12\right].
\]

\begin{definition}[Gaussian continued fraction]
\label{def:gaussian-cf}
For $\xi\in\mathbb C$, put $\xi_0=\xi$
and define recursively
\[
a_j=\mathcal N_-(\xi_j),
\qquad
\xi_{j+1}=\frac1{\xi_j-a_j},
\]
whenever $\xi_j\notin\mathbb Z[i]$.
The algorithm terminates when some
$\xi_j\in\mathbb Z[i]$.

We denote the resulting finite or infinite
expansion by
\[
\xi=[a_0;a_1,a_2,\ldots]_{\mathbb Z[i]}.
\]
The numbers $a_j\in\mathbb Z[i]$ are its
Gaussian partial quotients, and the
$\xi_j$ are its complete quotients.
\end{definition}

This is a nearest-Gaussian-integer
continued-fraction algorithm of Hurwitz
type \cite{Hurwitz,DaniNogueira},
with the tie-breaking convention fixed
in Definition~\ref{def:gaussian-cf}.

The convergents $p_j/q_j$ are defined by
\[
\begin{aligned}
&p_{-2}=0,\qquad p_{-1}=1,\\
&q_{-2}=1,\qquad q_{-1}=0,
\end{aligned}
\]
and
\[
p_j=a_jp_{j-1}+p_{j-2},
\qquad
q_j=a_jq_{j-1}+q_{j-2}.
\]
Our convention is deterministic, including
at rounding boundaries. In particular,
it need not commute with complex
conjugation at those boundaries.

The first digit records the nearest
Gaussian lattice point, while subsequent
digits measure increasingly fine
reciprocal displacements. If
\[
\xi=a_0+r,\qquad r\ne0,
\]
then
\[
\xi_1=\frac1r.
\]
Thus small coordinate remainders may
produce large subsequent partial
quotients. A relation between coordinate
displacement and geometric distance in
the $z$-plane additionally requires
control of the derivative of
$\phi_\mu$.

\subsection{The canonical non-real zero tail}

The relevant local analytic structure
is most conveniently expressed through
\[
H(z):=z^2W(z)=\Gamma(1+z)+z.
\]
Unlike $W$, the function $H$ is
holomorphic at the origin, with
\[
H(0)=1.
\]
Write
\[
H(z)=1+h_1z+h_2z^2+h_3z^3+O(z^4),
\]
where the coefficients are real.
For the Gamma specialization,
\[
h_1=1-\gamma,
\qquad
h_2=\frac{\gamma^2+\zeta(2)}2,
\]
and $\gamma$ denotes Euler's constant.

Define the odd holomorphic germ
\[
\mathcal A(z)
:=
\frac1\pi\operatorname{arsinh}
\bigl(\sin(\pi z)\bigr),
\]
using the branches normalized at the
origin. Its expansion is
\[
\mathcal A(z)
=
z-\frac{\pi^2}{3}z^3
+\frac{\pi^4}{6}z^5+O(z^7).
\]

For a positive integer $c$, consider
the local branch equation
\begin{equation}
\label{eq:canonical-branch}
W(z)-c=-i\mathcal A(z).
\end{equation}
Since
\[
\sinh(\pi\mathcal A(z))=\sin(\pi z),
\]
every nonzero solution of
\eqref{eq:canonical-branch} sufficiently
near the origin is a zero of $G$.
More precisely,
\[
S(z)=(-1)^{c+1}i.
\]

The following construction provides
the canonical zero sequence needed
throughout this article.

\begin{lemma}[Canonical non-real zero germ]
\label{lem:canonical-tail}
There exist $\varepsilon>0$ and a unique
holomorphic function $Z$ on
$|t|<\varepsilon$ satisfying
\[
Z(0)=1
\]
and
\begin{equation}
\label{eq:implicit-tail}
Z(t)^2
=
H(tZ(t))
+it^2Z(t)^2\mathcal A(tZ(t)).
\end{equation}

For every sufficiently large positive
integer $c$, put
\[
t_c=c^{-1/2},
\qquad
z_c^+:=t_cZ(t_c).
\]
Then $z_c^+$ is a simple non-real zero
of $G$ in the upper half-plane, and
\[
W(z_c^+)-c=-i\mathcal A(z_c^+),
\qquad
S(z_c^+)=(-1)^{c+1}i.
\]

Moreover,
\begin{equation}
\label{eq:tail-expansion}
\begin{aligned}
z_c^+
={}&t_c+\frac{h_1}{2}t_c^2
+\left(\frac{h_1^2}{8}
+\frac{h_2}{2}\right)t_c^3\\
&+\left(
\frac{h_1h_2+h_3}{2}
+\frac{i}{2}
\right)t_c^4
+O(t_c^5).
\end{aligned}
\end{equation}
In particular,
\[
\Re z_c^+\sim c^{-1/2},
\qquad
\Im z_c^+\sim\frac1{2c^2},
\]
and
\[
\frac{\Im z_c^+}{(\Re z_c^+)^4}
\longrightarrow\frac12.
\]
The conjugate points
$z_c^-:=\overline{z_c^+}$ are simple
zeros in the lower half-plane.
\end{lemma}

\begin{proof}
Put $z=tZ$ and $c=t^{-2}$ in
\eqref{eq:canonical-branch}.
Multiplication by $t^2Z^2$ gives
\[
Z^2-H(tZ)-it^2Z^2\mathcal A(tZ)=0.
\]
The left side is holomorphic near
$(t,Z)=(0,1)$, vanishes there, and
has derivative $2$ with respect to
$Z$ at that point. The holomorphic
implicit-function theorem therefore
gives a unique germ $Z(t)$ with
$Z(0)=1$.

Write
\[
Z(t)=1+\alpha t+\beta t^2+
(\delta+i\eta)t^3+O(t^4),
\]
with real coefficients initially
to be determined. Substituting the
expansions of $H$ and $\mathcal A$
into \eqref{eq:implicit-tail} and
comparing successive powers of $t$
gives
\[
\alpha=\frac{h_1}{2},
\qquad
\beta=\frac{h_1^2}{8}+\frac{h_2}{2},
\]
and
\[
\delta=\frac{h_1h_2+h_3}{2},
\qquad
\eta=\frac12.
\]
This proves \eqref{eq:tail-expansion}.

For $t=t_c>0$ sufficiently small,
the expansion gives
\[
\Im(tZ(t))=\frac12t^4+O(t^5)>0.
\]
Equation \eqref{eq:implicit-tail}
is equivalent, for $t\ne0$, to
\eqref{eq:canonical-branch}.
Consequently
\[
\sin(\pi W(z_c^+))
=(-1)^{c+1}i\sin(\pi z_c^+),
\]
and hence $G(z_c^+)=0$.

The zero is simple. Indeed,
\[
W'(z)+i\mathcal A'(z)
=-2z^{-3}+O(z^{-2})
\]
near the origin. Thus the selected
branch equation has a simple zero
at $z_c^+$ for large $c$.
The complementary factor in the
factorization of $G$ is nonzero
there, since
$\sin(\pi z_c^+)\ne0$.
The simplicity of $z_c^+$ follows.

Finally, $G$ is real-symmetric,
so complex conjugation gives the
corresponding simple lower zero.
The remaining asymptotic assertions
follow directly from
\eqref{eq:tail-expansion}.
\end{proof}

The construction uses only the
holomorphic germ $H$ and the local
sheet equation. In particular, it
does not require any global
classification of Goodspeed zeros.

\subsection{Initial continued-fraction digits}

At the canonical upper zeros, the
exact branch identity yields
\begin{equation}
\label{eq:phase-tail-identity}
\phi_\mu(z_c^+)
=
-\mu c-\frac12+K_\mu(z_c^+),
\qquad
K_\mu(z):=z+i\mu\mathcal A(z).
\end{equation}
The four correction germs have the
expansions
\begin{equation}
\label{eq:four-corrections}
K_\mu(z)=
\begin{cases}
(1+i)z+O(z^3),&\mu=1,\\
(1-i)z+O(z^3),&\mu=-1,\\
2z+O(z^3),&\mu=-i,\\
\dfrac{\pi^2}{3}z^3+O(z^5),
&\mu=i.
\end{cases}
\end{equation}

Equation~\eqref{eq:phase-tail-identity} is the
specialization of the original Goodspeed
phase coordinate $\phi_\mu=z-\mu W-\frac12$
to the canonical upper zero branch
$W(z_c^+)=c-i\mathcal A(z_c^+)$.
The four choices of $\mu$ are evaluated
at the same zeros and do not represent
four different Family assignments.

\begin{lemma}[Stabilization of the first
Gaussian digits]
\label{lem:initial-digits}
For every
$\mu\in\{1,-1,i,-i\}$ and every
sufficiently large integer $c$,
the Gaussian continued fraction of
$\phi_\mu(z_c^+)$ begins with
\[
a_0(c)=-\mu c,\qquad a_1(c)=-2.
\]
Its third complete quotient is
given exactly by
\begin{equation}
\label{eq:third-complete-quotient}
\xi_2(c)
=
\frac12-\frac1{4K_\mu(z_c^+)}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:tail-expansion},
the real part of $z_c^+$ is positive
and tends to zero, while its
imaginary part is of smaller order.

Equation \eqref{eq:four-corrections}
therefore shows that
\[
\Re K_\mu(z_c^+)>0,
\qquad
K_\mu(z_c^+)\longrightarrow0
\]
for each of the four orientations.

It follows from
\eqref{eq:phase-tail-identity}
and the prescribed tie convention
that the nearest Gaussian integer is
\[
a_0(c)=-\mu c.
\]
The first remainder is
\[
r_c=-\frac12+K_\mu(z_c^+),
\]
so
\[
\xi_1(c)=\frac1{r_c}
\longrightarrow-2.
\]
Since $-2$ lies in the interior of
its Gaussian rounding square, we
have $a_1(c)=-2$ eventually.

Finally,
\[
\xi_2(c)
=
\frac1{\xi_1(c)+2}
=
\frac{r_c}{1+2r_c}
=
\frac12-\frac1{4K_\mu(z_c^+)},
\]
as claimed.
\end{proof}

The identity
\eqref{eq:third-complete-quotient}
is the starting point for the
four asymptotic digit-growth laws
derived in Section~\ref{sec:canonical-asymptotics}. The exceptional
cancellation
\[
K_i(z)=z-\mathcal A(z)
=\frac{\pi^2}{3}z^3+O(z^5)
\]
will be particularly important:
it produces a different growth
scale from the other three
orientations and ultimately
underlies the finite symbolic law
of Section~\ref{sec:symbolic-law}.

\section{The logarithmic phase correction}
\label{sec:logarithmic-correction}

We now examine the Gaussian continued fractions
of the phase coordinates at Goodspeed zeros of
sufficiently large imaginary part. Unlike the
canonical-tail results of Section~\ref{sec:preliminaries}, the
statements here apply to every non-real zero
above an explicit height, without assuming
any analytic Type classification.

Put
\[
y_*:=\frac{\operatorname{arsinh}(1)}{\pi},
\qquad
r_*:=e^{-2\pi y_*}=3-2\sqrt2.
\]
For $\mu\in\{1,-1\}$, define
\[
\mathcal H_\mu
:=
\{z\in\mathbb C:\Im z>0,\ 
\mu\Im W(z)>0\}.
\]
On this domain set
\[
D_\mu(z):=
\frac{
\operatorname{Log}(1-e^{2\pi i\mu W(z)})
-
\operatorname{Log}(1-e^{2\pi iz})
}{i\pi},
\]
where $\operatorname{Log}$ denotes the
principal logarithm, and put
\[
B_\mu(z):=\phi_\mu(z)+D_\mu(z).
\]
Both logarithms are analytic on
$\mathcal H_\mu$, since their exponential
arguments have modulus less than one.

The exponential representation of the sine
function gives the exact identity
\begin{equation}
\label{eq:logarithmic-sheet-identity}
S(z)=\mu i\exp(i\pi B_\mu(z)).
\end{equation}
Consequently, at a Goodspeed zero in
$\mathcal H_\mu$,
\[
B_\mu(z)\in\mathbb Z.
\]
Indeed, $S(z)=\pm i$, so
$\exp(i\pi B_\mu(z))=\pm1$.

The following result expresses the correction
$D_\mu$ entirely in terms of $z$.

\begin{theorem}[Exact logarithmic correction
and first Gaussian digit]
\label{thm:universal-correction}
Let $z=x+iy$ be a zero of $G$ with
$y>y_*$, and choose
\[
\mu=\operatorname{sgn}\Im W(z).
\]
Then $\mu\in\{1,-1\}$, and
\[
k:=B_\mu(z)\in\mathbb Z.
\]
Put
\[
q:=e^{2\pi iz},
\qquad |q|=e^{-2\pi y}<r_*,
\]
and define
\begin{equation}
\label{eq:lambda-definition}
\Lambda(q):=
\frac{2}{
1-q+\sqrt{1-6q+q^2}},
\end{equation}
where the square root is the analytic
branch equal to $1$ at $q=0$.

Then
\begin{equation}
\label{eq:exact-logarithmic-correction}
D_\mu(z)=\frac{\operatorname{Log}\Lambda(q)}
{i\pi},
\qquad
\phi_\mu(z)=k+\frac{i}{\pi}
\operatorname{Log}\Lambda(q).
\end{equation}
Moreover,
\begin{equation}
\label{eq:universal-correction-bound}
0<|D_\mu(z)|<y_*<\frac12.
\end{equation}
In particular, with the rounding convention
of Definition~\ref{def:gaussian-cf},
\begin{equation}
\label{eq:first-digit-high}
\mathcal N_-(\phi_\mu(z))=k.
\end{equation}
Thus the first Gaussian partial quotient
equals the exact logarithmic location
coordinate at every such zero.
\end{theorem}

\begin{proof}
At a zero of $G$,
\[
|\sin(\pi W(z))|=|\sin(\pi z)|.
\]
Since
\[
|\sin(\pi z)|\ge\sinh(\pi y)>1
\]
for $y>y_*$, the value $W(z)$ cannot
be real. Hence the stated choice of
$\mu$ is well defined and
$z\in\mathcal H_\mu$.

Write
\[
p=e^{2\pi i\mu W(z)},
\qquad
\lambda=e^{i\pi D_\mu(z)}.
\]
Then $|p|<1$, and the definition of
$D_\mu$ gives
\[
\lambda=\frac{1-p}{1-q}.
\]
Since $B_\mu(z)=k$, we also have
\[
\mu W(z)=z-\frac12+D_\mu(z)-k,
\]
and therefore
\[
p=-q\lambda^2.
\]
Combining these identities yields
\begin{equation}
\label{eq:lambda-quadratic}
q\lambda^2-(1-q)\lambda+1=0.
\end{equation}

Put $r=|q|<r_*$. Since
\[
|p|=r|\lambda|^2<1,
\]
we have $|\lambda|<r^{-1/2}$.

On the circle $|\lambda|=r^{-1/2}$,
\[
|q\lambda^2+1|\le2,
\]
whereas
\[
|(1-q)\lambda|
\ge\frac{1-r}{\sqrt r}>2,
\]
the last inequality following from
$r<3-2\sqrt2$.
Rouch\'e's theorem shows that
\eqref{eq:lambda-quadratic} has exactly
one root inside this circle.

That root is the analytic solution
tending to $1$ as $q\to0$, namely
$\Lambda(q)$ in
\eqref{eq:lambda-definition}.
Thus $\lambda=\Lambda(q)$.

The discriminant $1-6q+q^2$ has
positive real part throughout
$|q|<r_*$, and consequently
$\Lambda(q)$ has positive real part.
Furthermore, both $1-p$ and $1-q$
lie in the open right half-plane.
Their principal logarithms have
arguments in $(-\pi/2,\pi/2)$.
It follows that
\[
\operatorname{Log}(1-p)
-\operatorname{Log}(1-q)
=
\operatorname{Log}\Lambda(q),
\]
establishing
\eqref{eq:exact-logarithmic-correction}.

It remains to prove the uniform bound.
Write
\[
u(q):=\Lambda(q)-1.
\]
Equation~\eqref{eq:lambda-quadratic}
is equivalent to
\[
u=q(1+u)(2+u).
\]
Applying the Lagrange inversion formula
\cite{FlajoletSedgewick} gives, for $n\ge1$,
\[
[q^n]\operatorname{Log}\Lambda(q)
=
\frac1n[t^{n-1}]
(1+t)^{n-1}(2+t)^n>0.
\]
Thus the Taylor series of
$\operatorname{Log}\Lambda$ has
strictly positive coefficients.
For $|q|=r<r_*$, it follows that
\[
|\operatorname{Log}\Lambda(q)|
\le\log\Lambda(r).
\]
Since $\Lambda(r)$ increases on
$(0,r_*)$ and
\[
\Lambda(r_*)=1+\sqrt2,
\]
we obtain
\[
|\operatorname{Log}\Lambda(q)|
<
\log(1+\sqrt2)
=\operatorname{arsinh}(1).
\]
Dividing by $\pi$ proves the upper
bound in
\eqref{eq:universal-correction-bound}.

The correction cannot vanish.
Indeed, $D_\mu(z)=0$ would give
$\phi_\mu(z)=k$, hence
\[
\mu W(z)=z-k-\frac12.
\]
For $\mu=\pm1$, this implies
\[
\sin^2(\pi W(z))
=\cos^2(\pi z)
\]
and therefore
\[
\pi^2G(z)=1,
\]
contrary to $G(z)=0$.

Finally,
\[
\phi_\mu(z)=k-D_\mu(z),
\]
and $|D_\mu(z)|<1/2$ places
$\phi_\mu(z)$ strictly inside the
Gaussian rounding square centred
at $k$. Hence
$\mathcal N_-(\phi_\mu(z))=k$.
\end{proof}

The correction in
Theorem~\ref{thm:universal-correction}
is universal in the following sense:
once the sheet equation $S(z)=\pm i$
and the chosen orientation are fixed,
it depends on the zero only through
$q=e^{2\pi iz}$. The special
Gamma-theoretic structure of $W$
determines which values of $z$ are
actually Goodspeed zeros.

\noindent\textit{A combinatorial observation.}
The algebraic function appearing in the
logarithmic correction has the alternative
representation
\[
\Lambda(q)=
\frac{1-q-\sqrt{1-6q+q^2}}{2q}.
\]
Consequently,
\[
\Lambda(q)
=1+2q+6q^2+22q^3+90q^4+\cdots
\]
is the ordinary generating function
of the large Schr\"oder numbers
\cite{FlajoletSedgewick}.
Thus the universal logarithmic
correction arising from the Goodspeed
sheet equation is the logarithm of
a classical combinatorial generating
function. The present use of this
function concerns its analytic role
in the zero equation rather than
its enumerative interpretation.

We next quantify the resulting
continued-fraction digit.

\begin{theorem}[Exponential growth of the
next Gaussian digit]
\label{thm:high-second-digit}
Under the hypotheses of
Theorem~\ref{thm:universal-correction},
suppose additionally that
\[
r:=e^{-2\pi y}\le\frac1{2000},
\qquad
\delta_r:=2r+9r^2.
\]
Then
\begin{equation}
\label{eq:two-sided-correction}
\frac{2r}{\pi}(1-\delta_r)
\le |D_\mu(z)|
\le\frac{2r}{\pi}(1+\delta_r).
\end{equation}

The first complete Gaussian quotient after
the integer digit $k$ is
\[
\xi_1=-\frac1{D_\mu(z)}.
\]
It satisfies
\begin{equation}
\label{eq:high-complete-quotient}
\left|
\xi_1+\frac{i\pi}{2q}-i\pi
\right|<21r.
\end{equation}
Consequently, the next Gaussian partial
quotient $a_1=\mathcal N_-(\xi_1)$ satisfies
\begin{equation}
\label{eq:high-digit-approximation}
\left|
a_1-
\left(-\frac{i\pi}{2q}+i\pi\right)
\right|
\le\frac1{\sqrt2}+21r,
\end{equation}
and
\begin{equation}
\label{eq:high-digit-height}
\left|
|a_1|-\frac{\pi}{2}e^{2\pi y}
\right|<4.
\end{equation}

In particular, uniformly along any
sequence of upper Goodspeed zeros
whose imaginary parts tend to infinity,
\[
|a_1|\sim\frac{\pi}{2}e^{2\pi y}.
\]
\end{theorem}

\begin{proof}
Put
\[
\ell(q):=\operatorname{Log}\Lambda(q).
\]
Its Taylor expansion, obtained from
the Lagrange-inversion formula in the
preceding proof, begins
\begin{equation}
\label{eq:ell-expansion}
\ell(q)
=
2q+4q^2+\frac{38}{3}q^3
+48q^4+O(q^5).
\end{equation}
All its coefficients are positive.

We first establish the uniform remainder
bound
\begin{equation}
\label{eq:ell-remainder}
|\ell(q)-2q-4q^2|
\le18|q|^3,
\qquad |q|\le\frac1{16}.
\end{equation}
Indeed, direct substitution into
\eqref{eq:lambda-quadratic} and an
elementary logarithmic estimate give
\[
\Lambda(1/16)<\frac{289}{250},
\qquad
\log(289/250)<\frac{29}{200}.
\]
Using positivity of the Taylor
coefficients, with $R=1/16$, gives
\[
\begin{aligned}
|\ell(q)-2q-4q^2|
&\le
\left(\frac{|q|}{R}\right)^3
\bigl(\ell(R)-2R-4R^2\bigr)\\
&\le 18|q|^3.
\end{aligned}
\]

For $r\le1/2000$, write
\[
\ell(q)=2q(1+2q+e(q)),
\qquad
|e(q)|\le9r^2.
\]
The triangle inequality then gives
\[
2r(1-\delta_r)
\le|\ell(q)|
\le2r(1+\delta_r).
\]
Since
\[
|D_\mu(z)|=\frac{|\ell(q)|}{\pi},
\]
this proves
\eqref{eq:two-sided-correction}.

Next,
\[
\xi_1
=-\frac1{D_\mu(z)}
=-\frac{i\pi}{\ell(q)}
=-\frac{i\pi}{2q}
\frac1{1+2q+e(q)}.
\]
Elementary algebra gives
\[
\begin{aligned}
\left|
\frac1{1+2q+e(q)}-1+2q
\right|
&\le
\frac{13r^2+18r^3}
{1-2r-9r^2}.
\end{aligned}
\]
Consequently,
\[
\left|
\xi_1+\frac{i\pi}{2q}-i\pi
\right|
\le
\frac{\pi}{2}
\frac{13+18r}{1-2r-9r^2}\,r
<21r,
\]
where the final inequality holds
for $r\le1/2000$.
This proves
\eqref{eq:high-complete-quotient}.

Nearest-Gaussian rounding introduces
an error of modulus at most $1/\sqrt2$,
so \eqref{eq:high-digit-approximation}
follows.

Finally, since $|q|=r$,
\[
\left|-\frac{i\pi}{2q}\right|
=\frac{\pi}{2r}
=\frac{\pi}{2}e^{2\pi y}.
\]
Thus
\[
\left|
|a_1|-\frac{\pi}{2r}
\right|
\le
\frac1{\sqrt2}+21r+\pi<4.
\]
This establishes
\eqref{eq:high-digit-height} and
its asymptotic consequence.
\end{proof}

\begin{remark}[Geometric meaning and
limitations]
\label{rem:high-digit-meaning}
The magnitude of the digit $a_1$
records the height of a sufficiently
high Goodspeed zero, while its leading
complex direction depends on
\[
q=e^{2\pi ix}e^{-2\pi y}
\]
and hence on the real part modulo one.
In this sense the first two Gaussian
digits encode an integer location and
a finer exponential-scale correction.

These statements do not identify the
analytic Type of the zero. Nor does a
small phase-coordinate correction,
by itself, provide a corresponding
bound on geometric displacement in
the $z$-plane; such a conclusion
requires independent derivative or
inverse-function estimates.

The integer $k=B_\mu(z)$ is the exact
analytic location coordinate. Its
identification with an originally
assigned Type~2 continuation index,
where applicable, remains a separate
classification question.
\end{remark}

\section{Canonical-tail asymptotics}
\label{sec:canonical-asymptotics}

We now return to the canonical upper zero tail
$\{z_c^+\}$ constructed in Lemma~\ref{lem:canonical-tail}.
The imaginary parts of these zeros tend to zero,
so the high-altitude hypotheses of Section~\ref{sec:logarithmic-correction} do
not apply. Instead, the exact identity
\eqref{eq:third-complete-quotient} yields
four different asymptotic regimes.

For each $\mu\in\{1,-1,i,-i\}$, let
\[
\phi_\mu(z_c^+)
=
[a_0^{(\mu)}(c);a_1^{(\mu)}(c),
a_2^{(\mu)}(c),\ldots]_{\mathbb Z[i]},
\]
and denote the corresponding complete quotients
by $\xi_j^{(\mu)}(c)$.

By Lemma~\ref{lem:initial-digits}, for all
sufficiently large $c$,
\[
a_0^{(\mu)}(c)=-\mu c,
\qquad
a_1^{(\mu)}(c)=-2,
\]
and
\begin{equation}
\label{eq:tail-xi2}
\xi_2^{(\mu)}(c)
=
\frac12-\frac{1}{4K_\mu(z_c^+)}.
\end{equation}
Since Gaussian rounding changes a complex
number by at most $1/\sqrt2$, the growth
of $a_2^{(\mu)}(c)$ is governed by the
corresponding complete quotient.

\begin{theorem}[Four asymptotic digit laws]
\label{thm:four-digit-laws}
As $c\to\infty$ through the positive integers,
the Gaussian partial quotients
$a_2^{(\mu)}(c)$ satisfy
\begin{align}
\lim_{c\to\infty}
\frac{a_2^{(1)}(c)}{\sqrt c}
&=\frac{-1+i}{8},
\label{eq:digit-law-plus}\\
\lim_{c\to\infty}
\frac{a_2^{(-1)}(c)}{\sqrt c}
&=\frac{-1-i}{8},
\label{eq:digit-law-minus}\\
\lim_{c\to\infty}
\frac{a_2^{(-i)}(c)}{\sqrt c}
&=-\frac18,
\label{eq:digit-law-minus-i}\\
\lim_{c\to\infty}
\frac{a_2^{(i)}(c)}{c^{3/2}}
&=-\frac{3}{4\pi^2}.
\label{eq:digit-law-plus-i}
\end{align}

For $\mu=\pm i$, the digits
$a_2^{(\mu)}(c)$ are real integers
for all sufficiently large $c$.
More precisely,
\begin{equation}
\label{eq:imaginary-xi2-laws}
\begin{aligned}
\Im\xi_2^{(-i)}(c)
&=\frac{1}{16c}+O(c^{-3/2}),\\
\Im\xi_2^{(i)}(c)
&=\frac{9}{8\pi^2}+O(c^{-1/2}).
\end{aligned}
\end{equation}

In the exceptional orientation $\mu=i$,
there is a refined expansion
\begin{equation}
\label{eq:refined-xi2-expansion}
\begin{aligned}
\xi_2^{(i)}(c)
={}&-\frac{3}{4\pi^2}c^{3/2}
+\frac{9h_1}{8\pi^2}c\\
&+
\left(
-\frac{27h_1^2}{32\pi^2}
+\frac{9h_2}{8\pi^2}
-\frac38
\right)\sqrt c\\
&+D_0+\frac{9i}{8\pi^2}
+O(c^{-1/2}),
\end{aligned}
\end{equation}
where
\[
D_0
=
\frac12+\frac{3h_1}{16}
+\frac{3}{8\pi^2}
\bigl(h_1^3-3h_1h_2+3h_3\bigr)
\]
is real.

Consequently,
\begin{equation}
\label{eq:integer-digit-expansion}
\begin{aligned}
a_2^{(i)}(c)
={}&-\frac{3}{4\pi^2}c^{3/2}
+\frac{9h_1}{8\pi^2}c\\
&+
\left(
-\frac{27h_1^2}{32\pi^2}
+\frac{9h_2}{8\pi^2}
-\frac38
\right)\sqrt c
+O(1).
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
Put $t=c^{-1/2}$ and write
$z_c=z_c^+$ for brevity.
By \eqref{eq:tail-expansion},
\begin{equation}
\label{eq:tail-short-expansion}
z_c=t+\alpha t^2+\beta t^3
+(\delta+i/2)t^4+O(t^5),
\end{equation}
where
\[
\alpha=\frac{h_1}{2},
\qquad
\beta=\frac{h_1^2}{8}+\frac{h_2}{2},
\qquad
\delta=\frac{h_1h_2+h_3}{2}.
\]
In particular,
\[
z_c=t(1+O(t)),
\qquad
\Im z_c=\frac12t^4+O(t^5).
\]

For $\mu=1$, equation
\eqref{eq:four-corrections} gives
\[
K_1(z)=(1+i)z+O(z^3).
\]
Hence \eqref{eq:tail-xi2} implies
\[
\xi_2^{(1)}(c)
=
-\frac{1}{4(1+i)z_c}+O(1)
=
\frac{-1+i}{8}t^{-1}+O(1).
\]
Similarly,
\[
\xi_2^{(-1)}(c)
=
\frac{-1-i}{8}t^{-1}+O(1).
\]
Since nearest-Gaussian rounding introduces
a bounded error, these identities prove
\eqref{eq:digit-law-plus} and
\eqref{eq:digit-law-minus}.

For $\mu=-i$, we have
\[
K_{-i}(z)=z+\mathcal A(z)
=2z-\frac{\pi^2}{3}z^3+O(z^5),
\]
and therefore
\begin{equation}
\label{eq:minus-i-xi2}
\xi_2^{(-i)}(c)
=
\frac12-\frac{1}{8z_c}+O(z_c).
\end{equation}
It follows that
\[
\xi_2^{(-i)}(c)
=-\frac18t^{-1}+O(1).
\]
Moreover,
\[
\Im\left(-\frac{1}{8z_c}\right)
=
\frac{\Im z_c}{8|z_c|^2}
=
\frac{t^2}{16}+O(t^3).
\]
The remaining analytic terms in
\eqref{eq:minus-i-xi2} have real
Taylor coefficients and contribute
$O(t^4)$ to the imaginary part.
Thus
\[
\Im\xi_2^{(-i)}(c)
=
\frac{1}{16c}+O(c^{-3/2}).
\]
This proves the third limit and the
first identity in
\eqref{eq:imaginary-xi2-laws}.

The exceptional orientation $\mu=i$
requires a more detailed expansion.
Using the series for $\mathcal A$,
\[
K_i(z)
=z-\mathcal A(z)
=
\frac{\pi^2}{3}z^3
-\frac{\pi^4}{6}z^5+O(z^7).
\]
Consequently,
\begin{equation}
\label{eq:plus-i-laurent}
\begin{aligned}
\xi_2^{(i)}(c)
&=\frac12-\frac{1}{4K_i(z_c)}\\
&=\frac12
-\frac{3}{4\pi^2}z_c^{-3}
-\frac38z_c^{-1}
+O(z_c).
\end{aligned}
\end{equation}

From \eqref{eq:tail-short-expansion},
\[
z_c^{-1}
=
t^{-1}-\alpha+O(t)
\]
and
\begin{equation}
\label{eq:inverse-cube-expansion}
\begin{aligned}
z_c^{-3}
={}&t^{-3}-3\alpha t^{-2}
+(6\alpha^2-3\beta)t^{-1}\\
&-10\alpha^3+12\alpha\beta
-3\delta-\frac{3i}{2}
+O(t).
\end{aligned}
\end{equation}
Substituting these expressions into
\eqref{eq:plus-i-laurent}, and then
using the stated values of
$\alpha,\beta,\delta$, gives
\eqref{eq:refined-xi2-expansion}.

In particular,
\[
\Im\xi_2^{(i)}(c)
=
\frac{9}{8\pi^2}+O(c^{-1/2}).
\]
The limiting imaginary parts for
$\mu=i$ and $\mu=-i$ both lie strictly
between $-1/2$ and $1/2$.
Therefore their nearest Gaussian
integers have zero imaginary part
for all sufficiently large $c$.
This establishes the eventual
reality assertion.

Finally, rounding the real part of
\eqref{eq:refined-xi2-expansion}
changes it by at most $1/2$.
This proves
\eqref{eq:integer-digit-expansion},
and its leading term proves
\eqref{eq:digit-law-plus-i}.
\end{proof}

The different growth scales arise from
the orders of vanishing of the correction
germs $K_\mu$ at the origin. For
$\mu=1,-1,-i$, these germs have simple
zeros, whereas $K_i$ has a zero of
order three. The reciprocal operation
in \eqref{eq:tail-xi2} magnifies this
difference into the respective
$c^{1/2}$ and $c^{3/2}$ laws.

\subsection{Recovery of the Wilson--Gamma germ}

The exceptional orientation $\mu=i$
has a further consequence: the
asymptotic behaviour of a single
integer-valued digit sequence retains
analytic information about $H$.

\begin{corollary}[Recovery of two germ
coefficients from Gaussian digits]
\label{cor:digit-germ-recovery}
Let
\[
A_0:=\frac{3}{4\pi^2},
\qquad
b_c:=a_2^{(i)}(c).
\]
The following limits exist:
\begin{equation}
\label{eq:recovery-L1}
L_1:=
\lim_{c\to\infty}
\frac{b_c+A_0c^{3/2}}{c},
\end{equation}
and
\begin{equation}
\label{eq:recovery-L2}
L_2:=
\lim_{c\to\infty}
\frac{
b_c+A_0c^{3/2}-L_1c
}{\sqrt c}.
\end{equation}
They determine the first two
nonconstant coefficients of
$H(z)=1+h_1z+h_2z^2+\cdots$ by
\begin{equation}
\label{eq:h1-recovery}
h_1=\frac{8\pi^2}{9}L_1
\end{equation}
and
\begin{equation}
\label{eq:h2-recovery}
h_2=
\frac{8\pi^2}{9}
\left(L_2+\frac38\right)
+\frac34h_1^2.
\end{equation}
In the Gamma specialization, this
recovers Euler's constant through
\[
\gamma=1-\frac{8\pi^2}{9}L_1.
\]
\end{corollary}

\begin{proof}
Equation~\eqref{eq:integer-digit-expansion}
gives
\[
b_c+A_0c^{3/2}
=
\frac{9h_1}{8\pi^2}c+O(\sqrt c).
\]
Dividing by $c$ and passing to
the limit yields
\[
L_1=\frac{9h_1}{8\pi^2},
\]
which proves \eqref{eq:h1-recovery}.

Subtracting $L_1c$ from the refined
expansion and dividing by $\sqrt c$
gives
\[
L_2=
-\frac{27h_1^2}{32\pi^2}
+\frac{9h_2}{8\pi^2}
-\frac38.
\]
Rearranging proves
\eqref{eq:h2-recovery}.
Finally, $h_1=1-\gamma$ by the
definition of $H$.
\end{proof}

\begin{remark}[Information retained under
integer quantization]
\label{rem:quantized-recovery}
The sequence $\{b_c\}$ consists of
ordinary integers for all sufficiently
large $c$. Nevertheless, its asymptotic
growth determines $h_1$ and $h_2$
exactly.

The general problem of recovering
real parameters from integer-part
sequences has precedents in the
theory of Beatty sequences; see,
for example, Graham and O'Bryant
\cite{GrahamOBryant}. The distinctive
feature here is that the rounded
data arise as Gaussian partial
quotients of analytically defined
phase coordinates, and that their
asymptotic coefficients determine
the local Wilson--Gamma germ.

This is a coarse reconstruction from
the canonically indexed digit sequence,
not a new determination of the full
Wilson--Gamma germ. In particular,
the bounded rounding error in
\eqref{eq:integer-digit-expansion}
prevents the same direct limiting
argument from isolating the constant
term $D_0$.

For the Gamma specialization,
$h_2=(\gamma^2+\zeta(2))/2$, so the
recovery is consistent with the
classical identity $\zeta(2)=\pi^2/6$.
No new independent evaluation of
$\zeta(2)$ is claimed.
\end{remark}

The next section uses the finer
consequence of
\eqref{eq:refined-xi2-expansion}:
\[
\Re\xi_2^{(i)}(c)
=
-A_0c^{3/2}
+\frac{9h_1}{8\pi^2}c
+O(\sqrt c),
\]
while
\[
\Im\xi_2^{(i)}(c)
\longrightarrow
\frac{9}{8\pi^2}.
\]
The fractional parts of the real
complete quotients will be shown to
be equidistributed modulo one.
Combined with Gaussian rounding,
this produces the finite symbolic
law of Section~\ref{sec:symbolic-law}.

\section{A finite symbolic law}
\label{sec:symbolic-law}

The exceptional orientation $\mu=i$ exhibits
a further phenomenon. Although the third
Gaussian partial quotient $a_2^{(i)}(c)$
diverges at order $c^{3/2}$, the subsequent
digit $a_3^{(i)}(c)$ eventually belongs to
a finite set of Gaussian integers. Moreover,
every member of this set occurs with an
explicit limiting frequency.

Throughout this section, abbreviate
\[
\xi_j(c):=\xi_j^{(i)}(c),
\qquad
a_j(c):=a_j^{(i)}(c),
\]
and put
\begin{equation}
\label{eq:symbolic-constants}
A_0:=\frac{3}{4\pi^2},
\qquad
b:=\frac{9}{8\pi^2}.
\end{equation}
In particular,
\[
0<b<\frac12.
\]

\subsection{Equidistribution of the canonical phase}

By Theorem~\ref{thm:four-digit-laws},
the imaginary part of $\xi_2(c)$
eventually lies strictly between
$-1/2$ and $1/2$. Hence $a_2(c)$
is a real integer for all sufficiently
large $c$.

Define the centred fractional part
\[
t_c:=\Re\xi_2(c)-a_2(c)
\in\left(-\frac12,\frac12\right].
\]

\begin{lemma}[Equidistribution of the centred phase]
\label{lem:phase-equidistribution}
The sequence $\{t_c\}$ is uniformly
distributed in $(-1/2,1/2]$.

Equivalently, for every interval
$I\subseteq(-1/2,1/2]$,
\[
\lim_{C\to\infty}
\frac1C
\#\{c\le C:t_c\in I\}
=|I|,
\]
where the finitely many indices for
which $t_c$ has not yet been defined
are omitted.
\end{lemma}

\begin{proof}
Equation~\eqref{eq:refined-xi2-expansion}
gives
\begin{equation}
\label{eq:real-phase-asymptotic}
\Re\xi_2(c)
=
-A_0c^{3/2}+Bc+D\sqrt c+E
+O(c^{-1/2}),
\end{equation}
where $B,D,E$ are real constants.
Specifically,
\[
B=\frac{9h_1}{8\pi^2},
\]
\[
D=
-\frac{27h_1^2}{32\pi^2}
+\frac{9h_2}{8\pi^2}
-\frac38,
\qquad E=D_0.
\]

Fix a nonzero integer $h$ and define
\[
f_h(x):=
h\bigl(-A_0x^{3/2}+Bx
+D\sqrt x+E\bigr).
\]
Then
\[
f_h''(x)
=
-\frac{3hA_0}{4\sqrt x}
-\frac{hD}{4x^{3/2}}.
\]
On every sufficiently large dyadic
interval $N<x\le2N$, this derivative
has constant sign and satisfies
\[
|f_h''(x)|\asymp_h N^{-1/2}.
\]
The classical van der Corput
second-derivative estimate
\cite{GrahamKolesnik} therefore gives
\[
\sum_{N<c\le2N}
e^{2\pi i f_h(c)}
=
O_h(N^{3/4}+N^{1/4}).
\]

Replacing $f_h(c)$ by
$h\Re\xi_2(c)$ changes each
exponential by $O_h(c^{-1/2})$,
according to
\eqref{eq:real-phase-asymptotic}.
The total additional error on the
dyadic interval is $O_h(\sqrt N)$.
Consequently,
\[
\sum_{N<c\le2N}
e^{2\pi ih\Re\xi_2(c)}
=
O_h(N^{3/4}).
\]
Summing over dyadic intervals gives
\[
\sum_{c\le C}
e^{2\pi ih\Re\xi_2(c)}
=o(C).
\]
By Weyl's criterion
\cite{KuipersNiederreiter},
the sequence $\Re\xi_2(c)$ is uniformly
distributed modulo one.

Since $a_2(c)$ is the nearest real
integer to $\Re\xi_2(c)$ eventually,
the centred fractional parts $t_c$
are uniformly distributed on
$(-1/2,1/2]$.
\end{proof}

\subsection{The limiting circular arc}

The next complete quotient is
\[
\xi_3(c)
=
\frac1{\xi_2(c)-a_2(c)}.
\]
By \eqref{eq:imaginary-xi2-laws},
\[
\xi_2(c)-a_2(c)
=
t_c+ib+O(c^{-1/2}).
\]
Since $b>0$, the denominators
are bounded away from zero for
all sufficiently large $c$.
It follows uniformly that
\begin{equation}
\label{eq:limiting-complete-quotient}
\xi_3(c)
=
g(t_c)+O(c^{-1/2}),
\qquad
g(t):=\frac1{t+ib}.
\end{equation}

The curve
\[
\mathcal C_b
:=
\left\{
\frac1{t+ib}:
-\frac12\le t\le\frac12
\right\}
\]
is a circular arc in the lower
half-plane. Indeed, writing
$g(t)=u(t)+iv(t)$ gives
\[
u(t)=\frac{t}{t^2+b^2},
\qquad
v(t)=-\frac{b}{t^2+b^2},
\]
and hence
\begin{equation}
\label{eq:limiting-circle}
u^2+
\left(v+\frac1{2b}\right)^2
=
\frac1{4b^2}.
\end{equation}

The arc is symmetric about the
imaginary axis:
\[
g(-t)=-\overline{g(t)}.
\]
Its Gaussian nearest-integer
digits are determined by the
rounding cells intersected by
$\mathcal C_b$.

\subsection{The 31-state theorem}

For $d>0$ satisfying $2db<1$,
define
\begin{equation}
\label{eq:vertical-boundaries}
I_d:=
\frac{1-\sqrt{1-4d^2b^2}}{2d},
\qquad
O_d:=
\frac{1+\sqrt{1-4d^2b^2}}{2d}.
\end{equation}
These are the positive solutions of
\[
\Re g(t)=d.
\]
For $j=0,1,\ldots,8$, put
\begin{equation}
\label{eq:horizontal-boundaries}
V_j:=
\sqrt{\frac{b}{j+1/2}-b^2}.
\end{equation}
These are the positive solutions of
\[
\Im g(t)=-j-\frac12.
\]

For a Gaussian integer $a$, define
its limiting frequency, when it exists,
by
\[
\nu(a):=
\lim_{C\to\infty}
\frac1C
\#\{c_0\le c\le C:a_3(c)=a\},
\]
where $c_0$ is any sufficiently
large fixed starting index.

\begin{theorem}[The 31-state symbolic law]
\label{thm:31-state-law}
For the canonical upper Goodspeed zeros
$z_c^+$ and the orientation $\mu=i$,
the Gaussian digit $a_3(c)$ eventually
belongs to the 31-element alphabet
\begin{equation}
\label{eq:31-state-alphabet}
\begin{aligned}
\mathscr A_3={}&
\{\pm4-ji:2\le j\le7\}\\
&{}\cup
\{\pm3-ji:j\in\{1,2,7,8\}\}\\
&{}\cup
\{\pm2-ji:j\in\{0,1,8,9\}\}\\
&{}\cup\{\pm1-9i,-9i\}.
\end{aligned}
\end{equation}

For every $a\in\mathbb Z[i]$,
the limiting frequency exists and is
\begin{equation}
\label{eq:exact-state-frequency}
\nu(a)
=
\left|
\left\{
t\in[-1/2,1/2]:
\mathcal N_-(g(t))=a
\right\}
\right|,
\end{equation}
where the right-hand side denotes
Lebesgue length.

Every $a\in\mathscr A_3$ has
strictly positive frequency, and
\[
\nu(a)=0
\qquad(a\notin\mathscr A_3).
\]
The exact frequencies are given
in Table~\ref{tab:31-state-frequencies}.
In particular,
\[
\sum_{a\in\mathscr A_3}\nu(a)=1.
\]
\end{theorem}

\begin{proof}
We first determine the Gaussian
rounding cells intersected by
$\mathcal C_b$.

On the positive half of the arc,
$0\le t\le1/2$, the real part
$u(t)$ is nonnegative. Its maximum
is $1/(2b)<9/2$. The imaginary
part increases from $-1/b$ to
$-b/(1/4+b^2)$, crossing exactly
the horizontal half-integer lines
indexed by $j=0,\ldots,8$.

The vertical rounding boundaries
that meet this half-arc are
\[
u=\frac12,\quad
u=\frac32,\quad
u=\frac52,\quad
u=\frac72.
\]
Their intersections are described
by \eqref{eq:vertical-boundaries}.
The horizontal intersections are
the points in
\eqref{eq:horizontal-boundaries}.

A direct comparison gives the
strict ordering
\begin{equation}
\label{eq:boundary-order}
\begin{aligned}
0
&<I_{1/2}<I_{3/2}<V_8
<I_{5/2}<V_7<I_{7/2}\\
&<V_6<V_5<V_4<V_3<V_2
<O_{7/2}\\
&<V_1<O_{5/2}<V_0<\frac12.
\end{aligned}
\end{equation}

For completeness, this ordering
can be verified by finite rational
arithmetic. The classical bounds
\[
3.1415926<\pi<3.1415927
\]
imply
\[
\frac{1139863}{10^7}
<b<
\frac{1139864}{10^7}.
\]
Substitution into
\eqref{eq:vertical-boundaries}
and
\eqref{eq:horizontal-boundaries},
followed by squaring positive
quantities, gives the following
rational enclosures:
\[
\begin{array}{c|c}
\text{Endpoint}&\text{Strict enclosure}\\ \hline
I_{1/2}&(0.00651,0.00652)\\
I_{3/2}&(0.02009,0.02010)\\
V_8&(0.02042,0.02043)\\
I_{5/2}&(0.03566,0.03567)\\
V_7&(0.04696,0.04697)\\
I_{7/2}&(0.05674,0.05675)\\
V_6&(0.06740,0.06741)\\
V_5&(0.08793,0.08794)\\
V_4&(0.11107,0.11108)\\
V_3&(0.13990,0.13991)\\
V_2&(0.18055,0.18056)\\
O_{7/2}&(0.22896,0.22897)\\
V_1&(0.25099,0.25100)\\
O_{5/2}&(0.36433,0.36434)\\
V_0&(0.46365,0.46366)
\end{array}
\]
All the intervals are disjoint and
appear in the order asserted in
\eqref{eq:boundary-order}.
The comparisons are exact rational
inequalities; the terminating
decimals merely abbreviate
rationals with denominator $10^5$.

The strict ordering also shows that
the arc crosses rounding boundaries
without passing through a Gaussian
rounding-cell corner. Each crossing
is transverse.

Traversing the positive half-arc
from $t=0$ to $t=1/2$, the successive
Gaussian digits are
\[
\begin{gathered}
-9i,\quad
1-9i,\quad
2-9i,\quad
2-8i,\quad
3-8i,\quad
3-7i,\\
4-7i,\quad
4-6i,\quad
4-5i,\quad
4-4i,\quad
4-3i,\quad
4-2i,\\
3-2i,\quad
3-i,\quad
2-i,\quad
2.
\end{gathered}
\]
These are the 16 positive-half
states, including the central state
$-9i$.

By the symmetry
$g(-t)=-\overline{g(t)}$,
the negative half contributes
the 15 corresponding states with
negative real parts. Thus the full
arc meets precisely 31 Gaussian
rounding cells.

No other cell has the arc in its
closure: the arc is compact, the
crossings are transverse, and no
crossing occurs at a cell corner.
Consequently, the uniform
approximation
\eqref{eq:limiting-complete-quotient}
shows that
\[
a_3(c)\in\mathscr A_3
\]
for every sufficiently large $c$.
This establishes eventual alphabet
membership, not merely a statement
of density one.

It remains to establish the
frequencies. The finitely many
boundary parameters in
\eqref{eq:boundary-order}, together
with their negatives, partition
$[-1/2,1/2]$ into intervals on
which $\mathcal N_-(g(t))$ is
constant.

Fix one such state $a$.
Away from arbitrarily small
neighbourhoods of the partition
endpoints, the arc has positive
distance from the Gaussian
rounding boundaries. The error
$O(c^{-1/2})$ in
\eqref{eq:limiting-complete-quotient}
therefore cannot change the rounded
digit for sufficiently large $c$.

By Lemma~\ref{lem:phase-equidistribution},
the proportion of indices for which
$t_c$ lies in any fixed interval
converges to its length. The
proportion lying in the excluded
boundary neighbourhoods is bounded
by their total length in the limit.
Letting those neighbourhoods shrink
to zero proves
\eqref{eq:exact-state-frequency}.

The strict inequalities in
\eqref{eq:boundary-order} show that
every listed interval has positive
length. The exact expressions in
Table~\ref{tab:31-state-frequencies}
follow by subtracting consecutive
endpoints. Their total is one
because the intervals partition
$[-1/2,1/2]$ up to finitely many
boundary points.
\end{proof}

\begin{table}[ht]
\centering
\caption{The 31 Gaussian states and their
exact limiting frequencies. In each row
containing $\pm$, the stated frequency
belongs to each of the two Gaussian
integers separately, rather than to
their combined occurrence. The
single central state $-9i$ has
frequency $2I_{1/2}$.}
\label{tab:31-state-frequencies}
\medskip
\small
\begin{tabular}{@{}lcc@{}}
\hline
State(s) $a$
& Exact frequency $\nu(a)$
& Approx.\\
\hline
$-9i$
& $2I_{1/2}$ & $0.013035$\\
$\pm1-9i$
& $I_{3/2}-I_{1/2}$ & $0.013577$\\
$\pm2-9i$
& $V_8-I_{3/2}$ & $0.000332$\\
$\pm2-8i$
& $I_{5/2}-V_8$ & $0.015234$\\
$\pm3-8i$
& $V_7-I_{5/2}$ & $0.011299$\\
$\pm3-7i$
& $I_{7/2}-V_7$ & $0.009785$\\
$\pm4-7i$
& $V_6-I_{7/2}$ & $0.010660$\\
$\pm4-6i$
& $V_5-V_6$ & $0.020526$\\
$\pm4-5i$
& $V_4-V_5$ & $0.023143$\\
$\pm4-4i$
& $V_3-V_4$ & $0.028835$\\
$\pm4-3i$
& $V_2-V_3$ & $0.040650$\\
$\pm4-2i$
& $O_{7/2}-V_2$ & $0.048410$\\
$\pm3-2i$
& $V_1-O_{7/2}$ & $0.022025$\\
$\pm3-i$
& $O_{5/2}-V_1$ & $0.113344$\\
$\pm2-i$
& $V_0-O_{5/2}$ & $0.099321$\\
$\pm2$
& $\frac12-V_0$ & $0.036341$\\
\hline
\end{tabular}
\end{table}

\FloatBarrier

\begin{figure}[ht]
\centering
\includegraphics[width=0.99\textwidth]{16GaussianIntegers.pdf}
\caption{
The limiting third complete quotient \(g(t)=1/(t+ib)\), where \(b=9/(8\pi^2)\) and \(-1/2\le t\le1/2\), superimposed on the Gaussian nearest-integer rounding grid. The shaded cells are the 31 Gaussian rounding cells intersected by the arc. Each cell corresponds to a possible eventual value of the partial quotient \(a_3^{(i)}(c)\). The limiting frequency of a digit is determined by the length of the corresponding parameter interval, rather than by arclength.
}
\label{fig:16cells}
\end{figure}

\begin{example}[The central state $-9i$]
As a simple illustration of
Theorem~\ref{thm:31-state-law},
consider the central point $t=0$ of
the limiting circular arc. Since
\[
g(0)=-\frac{i}{b}
=-\frac{8\pi^2}{9}i
\approx-8.772982i,
\]
its nearest Gaussian integer is $-9i$.

The condition
\[
\mathcal N_-(g(t))=-9i
\]
holds precisely when
\[
-I_{1/2}<t<I_{1/2},
\]
apart from the irrelevant choice of
rounding convention at the endpoints,
where
\[
I_{1/2}
=1-\sqrt{1-b^2},
\qquad
b=\frac{9}{8\pi^2}.
\]
By the equidistribution established in
Lemma~\ref{lem:phase-equidistribution},
the limiting frequency of this state is
therefore
\[
\nu(-9i) =2I_{1/2} =2\left(
1-\sqrt{1-\frac{81}{64\pi^4}}
\right) \approx0.013035364.
\]
Thus approximately $1.3035\%$ of the
canonical indices eventually produce
the Gaussian digit \\
$a_3^{(i)}(c)=-9i$, in the sense of limiting frequency.
\end{example}

\begin{example}
Consider the upper canonical branch equation
\[
W(z)-1000=-i\mathcal A(z).
\]
Numerical solution gives
\[
z_{1000}^+
\approx
0.03185028725517443
+5.09399654074228\cdot10^{-7}i.
\]
For $\mu=i$, the corresponding phase coordinate is
\[
\phi_i(z_{1000}^+)
\approx
-0.499894231753922
-999.999999994942i.
\]
Its Gaussian continued fraction begins
\[
\phi_i(z_{1000}^+)
=[-1000i;-2,-2363,-4-3i,\ldots]_{\mathbb Z[i]}.
\]
Indeed, the third complete quotient is
\[
\xi_2^{(i)}(1000)
\approx-2363.158363433+0.113035250i,
\]
so that $a_2^{(i)}(1000)=-2363$ and
\[
t_{1000}\approx-0.158363433.
\]
The next complete quotient is
\[
\xi_3^{(i)}(1000)
\approx-4.183317438-2.985931305i.
\]
Hence
\[
a_3^{(i)}(1000)=-4-3i,
\]
one of the 31 states in
Theorem~\ref{thm:31-state-law}.

For comparison, the limiting circular arc gives
\[
g(t_{1000})
\approx-4.159593-2.993978i.
\]
Both points lie inside the Gaussian rounding
cell centred at $-4-3i$, illustrating the
asymptotic approximation
\eqref{eq:limiting-complete-quotient}.
These calculations are numerical illustrations,
not interval certificates for this individual
zero.
\end{example}

\begin{remark}[Arithmetic and geometric
dependence of the frequency law]
\label{rem:symbolic-dependence}
The limiting distribution depends
on the parameter
\[
b=\frac{9}{8\pi^2},
\]
which arises from the quartic
imaginary displacement of the
canonical zeros and the cubic
cancellation in $K_i(z)$.

The coefficients $h_1,h_2$ of the
Wilson--Gamma germ affect the
lower-order real phase in
\eqref{eq:real-phase-asymptotic},
but they do not appear in the
limiting frequencies. Their
presence does not obstruct
equidistribution because the
leading fractional-power term has
nonzero coefficient.

The theorem describes frequencies
across the sequence of canonical
indices $c$. It is not a
Gauss--Kuzmin law for the digits
inside a single Gaussian continued
fraction. Nor does it assert that
successive digits or digit blocks
are independent.
\end{remark}

\begin{remark}[No global Type
discrimination]
\label{rem:symbolic-type}
The 31-state law concerns a specific
canonically constructed sequence of
non-real Goodspeed zeros. Its proof
uses neither a global classification
nor a proposed equivalence between
analytic Types and continued-fraction
digit patterns.

In particular, the existence of a
finite limiting symbolic alphabet
does not imply that different
Goodspeed Families possess
disjoint symbolic languages.
Such a conclusion would require
additional information about
independently classified zero
sequences.
\end{remark}

\section{Discussion}
\label{sec:discussion}

The preceding results exhibit two rather different
continued-fraction regimes for the non-real zeros
of the Goodspeed function. At sufficiently large
imaginary heights, the phase coordinates admit
an exact logarithmic correction, and their first
Gaussian partial quotient is an integer location
coordinate. The following digit has magnitude
asymptotic to
\[
\frac{\pi}{2}e^{2\pi\Im z},
\]
so that the continued fraction records both an
integer phase location and an exponentially finer
displacement. These conclusions do not require
a classification of the zero into a particular
analytic Type.

Near the origin, the canonical non-real zero
sequence exhibits a different phenomenon.
Although the zeros satisfy
\[
\Re z_c^+\sim c^{-1/2},
\qquad
\Im z_c^+\sim\frac{1}{2c^2},
\]
the Gaussian partial quotients of their phase
coordinates obey four distinct growth laws.
The distinction arises from the order of
vanishing of the correction germs $K_\mu$:
three have simple zeros at the origin,
whereas
\[
K_i(z)=z-\mathcal A(z)
=\frac{\pi^2}{3}z^3+O(z^5)
\]
has a zero of order three. This cancellation
is responsible for the exceptional
$c^{3/2}$ growth in
Theorem~\ref{thm:four-digit-laws}.

The exceptional orientation also illustrates
the retention of analytic information under
integer quantization. Although
$a_2^{(i)}(c)$ is eventually an ordinary
integer, its asymptotic expansion determines
the first two nonconstant coefficients of
\[
H(z)=\Gamma(1+z)+z.
\]
In particular, Corollary~
\ref{cor:digit-germ-recovery} recovers
Euler's constant from the asymptotic behaviour
of a single sequence of Gaussian partial
quotients. This is a reconstruction from
canonically indexed data; it is distinct from
the full inverse-rigidity results obtained
from the unlabelled non-real zero tail in
\cite{HambletonGoodspeed}.

The principal symbolic consequence is
Theorem~\ref{thm:31-state-law}. After
removing the diverging real Gaussian digit,
the next complete quotient approaches
\[
g(t)=\frac{1}{t+ib},
\qquad
b=\frac{9}{8\pi^2}.
\]
Equidistribution of the centred real phase
then produces a finite alphabet of exactly
31 Gaussian integers, each with a positive
and explicitly calculable limiting frequency.
The resulting distribution is determined by
the intersections of a circular arc with
Gaussian rounding cells. It is a distribution
across the canonical indices $c$, rather
than a Gauss--Kuzmin law for successive
digits of one fixed continued fraction.

An interesting feature is the different
dependence of these conclusions on the
Taylor coefficients of $H$. The
coefficient-recovery formulas involve
$h_1$ and $h_2$, whereas the limiting
31-state frequencies depend only on the
constant $b$, which arises from the
quartic imaginary displacement of the
canonical zeros and the cubic cancellation
in $K_i$. Thus the coarse symbolic
distribution retains less analytic
information than the diverging digit
sequence from which it is derived.

\subsection{Further questions}

Several directions merit investigation.
First, the local construction of the
canonical zero sequence uses the
holomorphic germ
\[
H(z)=z^2W(z)
\]
and its real Taylor coefficients, rather
than global properties of the Gamma
function. It is therefore natural to
consider other real-symmetric holomorphic
germs satisfying $H(0)=1$. One may ask
under which hypotheses the four
digit-growth laws and the limiting
31-state alphabet persist. A general
result of this kind would clarify which
features arise from the local trigonometric
sheet equation and which depend on the
specific Wilson--Gamma function.

Second, the recovery formulas of
Corollary~\ref{cor:digit-germ-recovery}
suggest investigating how much additional
information is retained by the full
integer sequence $\{a_2^{(i)}(c)\}$.
The bounded error introduced by nearest-
integer rounding prevents the direct
normalized-limit argument from recovering
all higher Taylor coefficients. Whether
more refined methods can overcome this
limitation remains open.

Finally, one may study continued-fraction
patterns associated with other independently
constructed sequences of Goodspeed zeros.
The present results concern the canonical
upper tail and do not imply that different
Goodspeed Families have disjoint digit
languages. In particular, the phase
coordinates studied here should not be
regarded as an intrinsic criterion for
global Type membership.

The results nevertheless show that the
non-real zeros of the Goodspeed function
support a precise arithmetic and symbolic
structure: their analytic geometry
determines continued-fraction growth,
integer-valued reconstruction formulas,
and explicit limiting digit frequencies.

\section*{AI Declaration}

Extended conversations with OpenAI's ChatGPT
(GPT-5.6 Sol), together with its Work Mode,
played a substantial role in the exploratory
development and preparation of this article.
The system assisted with symbolic and numerical
experimentation, proof strategies, the formulation
and testing of conjectures, and the drafting and
refinement of mathematical arguments and exposition.

In particular, these interactions contributed
to the investigation of Gaussian continued fractions
of the Goodspeed phase coordinates, the derivation
of the logarithmic phase correction, the asymptotic
analysis of the canonical non-real zero tail,
the coefficient-recovery formulas, and the
development of the finite symbolic alphabet
and its limiting frequency distribution.

AI-assisted calculations, drafts, and proposed
arguments were examined and revised during
the development of the manuscript. The author
has also undertaken further mathematical
verification, including independent scrutiny
of the principal results. The direction of the
research, the interpretation of numerical
experiments, the selection and presentation
of results, and responsibility for the final
mathematical claims rest with the author.

The author acknowledges the extensive use of
Wolfram Mathematica for symbolic and numerical
experimentation, high-precision computation,
and visualization, including the preparation
of the figure in this article.

\end{document}